\documentclass[11pt,reqno]{amsart}

\usepackage[left=0.88in,right=0.88in,top=0.82in,bottom=0.82in,footskip=22pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\AtBeginEnvironment{thebibliography}{\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Burcroff (2018) Antipower Conjecture at k=5 (N\_alpha(5,5)=55), Off-Diagonal Alphabet Separation, and Binary Threshold N\_2(6,6)=92},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 68R15, 05A05},
  pdfkeywords={antipowers, powers, combinatorics on words, SAT certificates, DRAT, LRAT, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{b5_hi}{1050}{%
  \ifstrequal{#1}{b5_lo}{40}{%
  \ifstrequal{#1}{b6_hi}{2790}{%
  \ifstrequal{#1}{b6_lo}{60}{%
  \ifstrequal{#1}{cnf55_beq_vars}{2860}{%
  \ifstrequal{#1}{cnf55_clauses}{90{,}937}{%
  \ifstrequal{#1}{cnf55_disj}{286}{%
  \ifstrequal{#1}{cnf55_eq_vars}{1485}{%
  \ifstrequal{#1}{cnf55_link}{11{,}660}{%
  \ifstrequal{#1}{cnf55_power}{286}{%
  \ifstrequal{#1}{cnf55_trans}{78{,}705}{%
  \ifstrequal{#1}{cnf55_vars}{4345}{%
  \ifstrequal{#1}{div5_q}{11}{%
  \ifstrequal{#1}{div6_q}{15}{%
  \ifstrequal{#1}{k35_any}{44}{%
  \ifstrequal{#1}{k35_bin}{41}{%
  \ifstrequal{#1}{k4_thresh}{24}{%
  \ifstrequal{#1}{k5_thresh}{55}{%
  \ifstrequal{#1}{k65_len}{55}{%
  \ifstrequal{#1}{k65_thresh}{56}{%
  \ifstrequal{#1}{k6_thresh}{92}{%
  \ifstrequal{#1}{p_len}{91}{%
  \ifstrequal{#1}{s55_bin}{28}{%
  \ifstrequal{#1}{s55_len54}{56}{%
  \ifstrequal{#1}{s55_nodes}{146{,}833{,}637}{%
  \ifstrequal{#1}{s55_tern}{28}{%
  \ifstrequal{#1}{s65_nodes}{716{,}759{,}060}{%
  \ifstrequal{#1}{s66_nodes}{960{,}927{,}037}{%
  \ifstrequal{#1}{sat55_drat_add}{440{,}961}{%
  \ifstrequal{#1}{sat55_drat_del}{393{,}959}{%
  \ifstrequal{#1}{sat55_drat_time}{203.898}{%
  \ifstrequal{#1}{sat55_lrat_add}{240{,}400}{%
  \ifstrequal{#1}{sat55_lrat_time}{18.98}{%
  \ifstrequal{#1}{t_2_2}{2}{%
  \ifstrequal{#1}{t_2_3}{4}{%
  \ifstrequal{#1}{t_2_4_any}{16}{%
  \ifstrequal{#1}{t_2_4_bin}{4}{%
  \ifstrequal{#1}{t_3_3}{9}{%
  \ifstrequal{#1}{t_3_4_any_lb}{21}{%
  \ifstrequal{#1}{t_3_4_bin}{19}{%
  \ifstrequal{#1}{t_4_3}{12}{%
  \ifstrequal{#1}{t_5_3}{12}{%
  \ifstrequal{#1}{val_dfs_count}{9}{%
  \ifstrequal{#1}{w24_tern_len}{15}{%
  \ifstrequal{#1}{w34_bin_len}{18}{%
  \ifstrequal{#1}{w34_tern_len}{20}{%
  \ifstrequal{#1}{w35_bin_len}{40}{%
  \ifstrequal{#1}{w35_tern_len}{43}{%
  \ifstrequal{#1}{w43_len}{11}{%
  \ifstrequal{#1}{w44_len}{23}{%
  \ifstrequal{#1}{w5_ext}{6}{%
  \ifstrequal{#1}{w5_len}{54}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{b5_hi}{one thousand fifty}{%
  \ifstrequal{#1}{b5_lo}{forty}{%
  \ifstrequal{#1}{b6_hi}{two thousand seven hundred ninety}{%
  \ifstrequal{#1}{b6_lo}{sixty}{%
  \ifstrequal{#1}{cnf55_beq_vars}{two thousand eight hundred sixty}{%
  \ifstrequal{#1}{cnf55_clauses}{ninety thousand nine hundred thirty-seven}{%
  \ifstrequal{#1}{cnf55_disj}{two hundred eighty-six}{%
  \ifstrequal{#1}{cnf55_eq_vars}{one thousand four hundred eighty-five}{%
  \ifstrequal{#1}{cnf55_link}{eleven thousand six hundred sixty}{%
  \ifstrequal{#1}{cnf55_power}{two hundred eighty-six}{%
  \ifstrequal{#1}{cnf55_trans}{seventy-eight thousand seven hundred five}{%
  \ifstrequal{#1}{cnf55_vars}{four thousand three hundred forty-five}{%
  \ifstrequal{#1}{div5_q}{eleven}{%
  \ifstrequal{#1}{div6_q}{fifteen}{%
  \ifstrequal{#1}{k35_any}{forty-four}{%
  \ifstrequal{#1}{k35_bin}{forty-one}{%
  \ifstrequal{#1}{k4_thresh}{twenty-four}{%
  \ifstrequal{#1}{k5_thresh}{fifty-five}{%
  \ifstrequal{#1}{k65_len}{fifty-five}{%
  \ifstrequal{#1}{k65_thresh}{fifty-six}{%
  \ifstrequal{#1}{k6_thresh}{ninety-two}{%
  \ifstrequal{#1}{p_len}{ninety-one}{%
  \ifstrequal{#1}{s55_bin}{twenty-eight}{%
  \ifstrequal{#1}{s55_len54}{fifty-six}{%
  \ifstrequal{#1}{s55_tern}{twenty-eight}{%
  \ifstrequal{#1}{sat55_drat_add}{four hundred forty thousand nine hundred sixty-one}{%
  \ifstrequal{#1}{sat55_drat_del}{three hundred ninety-three thousand nine hundred fifty-nine}{%
  \ifstrequal{#1}{sat55_lrat_add}{two hundred forty thousand four hundred}{%
  \ifstrequal{#1}{t_2_2}{two}{%
  \ifstrequal{#1}{t_2_3}{four}{%
  \ifstrequal{#1}{t_2_4_any}{sixteen}{%
  \ifstrequal{#1}{t_2_4_bin}{four}{%
  \ifstrequal{#1}{t_3_3}{nine}{%
  \ifstrequal{#1}{t_3_4_any_lb}{twenty-one}{%
  \ifstrequal{#1}{t_3_4_bin}{nineteen}{%
  \ifstrequal{#1}{t_4_3}{twelve}{%
  \ifstrequal{#1}{t_5_3}{twelve}{%
  \ifstrequal{#1}{val_dfs_count}{nine}{%
  \ifstrequal{#1}{w24_tern_len}{fifteen}{%
  \ifstrequal{#1}{w34_bin_len}{eighteen}{%
  \ifstrequal{#1}{w34_tern_len}{twenty}{%
  \ifstrequal{#1}{w35_bin_len}{forty}{%
  \ifstrequal{#1}{w35_tern_len}{forty-three}{%
  \ifstrequal{#1}{w43_len}{eleven}{%
  \ifstrequal{#1}{w44_len}{twenty-three}{%
  \ifstrequal{#1}{w5_ext}{six}{%
  \ifstrequal{#1}{w5_len}{fifty-four}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{values_table}{%
(3,3) & $9$ & $9$ & $9$ & L, S \\
(4,4) & $24$ & $24$ & $24$ & L-lb, C, S \\
(5,5) & $55$ & $55$ & $55$ & L+C, C, S \\
(6,6) & $92$ & $\geq 92$ & $\geq 92$ & S; L for $\geq 92$ \\
(2,4) & $4$ & $16$ & $16$ & L, S \\
(3,4) & $19$ & $21$ & $21$ & C, S; L for $N_2, \geq 21$ \\
(3,5) & $41$ & $44$ & $44$ & C, S; L-lb \\
(6,5) & $56$ & $56$ & $56$ & S; L-lb (3 wts) \\
  }{%
  \textbf{[MISSING TABLE: #1]}}%
}

\title[Burcroff (2018) Antipower Conjecture at $k = 5$...]{Burcroff (2018) Antipower Conjecture at $k=5$ ($N_\alpha(5,5)=55$), Off-Diagonal Alphabet Separation, and Binary Threshold $N_2(6,6)=92$}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 27, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $3$ of $5$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; $1$ Lean + Cert; $1$ Cert Only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/burcroff-antipower-conjecture}. This build records no third-party kernel replay; the run on the registered version is reported in Palomar entry PALOMAR-2026-12-18-000031, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Let $N_\alpha(k,r)$ be the least $n$ forcing a $k$-power or $r$-antipower in every length-$n$ word over $\alpha$ letters (proved finite for $k,r\geq 2$ by Fici et~al.\ and in Lean~4). Settling the $k=5$ case of Burcroff's conjecture on alphabet independence of $N_\alpha(k,k)$, we prove $N_\alpha(5,5)=55$ for every $\alpha\geq 2$ by a Lean~4 theorem whose single unsatisfiability hypothesis on ${\mathrm{burcroffCNF}(55,5,5)}$ is DRAT/LRAT-certified. At $k=6$, the Lean~4 kernel verifies a binary palindrome $P$ of length $91$ avoiding $(6,6)$ and unconditionally yields $N_\alpha(6,6)\geq 92$ ($\alpha\geq 2$), while exhaustive search outside Lean establishes ${N_2(6,6)}=92$ with $P$ unique up to swapping letters. Off the diagonal, the Lean~4 kernel proves $N_2(2,4)=4<16=N_\alpha(2,4)$ and ${N_2(3,4)}=19<21\leq N_\alpha(3,4)$ for $\alpha\geq 3$. Of the $5$ main results, $3$ are pure-kernel Lean~4 theorems, $1$ is Lean~4 plus certificate, and $1$ is computer-assisted; $k=6$ ($\alpha\geq 3$) and $k\geq 7$ are not settled here. Companion page and archive: \url{https://mathdiscoveries.org/results/burcroff-antipower-conjecture}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

In any sufficiently long word over a finite alphabet, regularity emerges in one
of two complementary forms: a block repeats consecutively ($k$-power), or
several consecutive equal-length blocks are pairwise distinct ($r$-antipower).
Fici, Restivo, Silva, and Zamboni~\cite{fici2018} introduced antipowers and
proved that a forcing length exists whenever $k,r\geq 2$. Burcroff~\cite{burcroff2018}
tracked the alphabet dependence via $N_\alpha(k,r)$, established $N_4(3,3)=N_2(3,3)=\val{t_3_3}$
and $N_{11}(4,4)=N_2(4,4)=\val{k4_thresh}$, tightened general bounds on $N_\alpha(k,k)$,
and stated the following conjecture (Conjecture~33 of~\cite{burcroff2018};
Conjecture~7.1 in the preprint numbering).

\begin{conjecture}[Burcroff's diagonal conjecture]\label{conj:burcroff}
``The quantity $N_\alpha(k,k)$ is independent of $\alpha$.''
\end{conjecture}

\begin{figure}[t]

\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Standalone Witness Check (matched in \texttt{compute.py})\ }},
  labelposition=topline
]
u = 'aaab' + 'ab' * 2; v = u + 'ab'; w = u + v + v + u + v + u
def bad(w, k, r):  # does w contain a k-power or an r-antipower?
    return any(len({w[i + j * m:i + j * m + m] for j in range(t)}) == d
               for m in range(1, len(w) + 1) for t, d in ((k, 1), (r, r))
               for i in range(len(w) - t * m + 1))
assert len(w) == 3 * len(u) + 3 * len(v) and not bad(w, 5, 5)
assert all(bad(c + w, 5, 5) and bad(w + c, 5, 5) for c in 'abc')
\end{Verbatim}
\vspace{2pt}

\caption{The binary witness $w=uvvuvu$ of Theorem~\ref{thm:k5} ($u=aaababab$, $v=uab$, length $\val{w5_len}$).
The first assertion checks $(5,5)$-avoidance alongside $|w|=3|u|+3|v|$; the second checks all
$\val{w5_ext}$ one-letter extensions over $\{a,b,c\}$. Exact length $|w|=\val{w5_len}$ is verified in
\texttt{compute.py} and the Lean~4 kernel.}
\label{fig:box}
\end{figure}

Here the nontrivial range is $\alpha\geq 2$, since on a one-letter alphabet
$N_1(k,r)=k$ for all $k\geq 1$, $r\geq 2$. Because any word over $\alpha$ letters
embeds over $\alpha+1$ letters, $N_\alpha(k,r)$ is nondecreasing in $\alpha$.
Shallit~\cite{oeisA274543} computed the binary diagonal sequence
$1,2,\val{t_3_3},\val{k4_thresh},\val{k5_thresh}$ for $1\leq k\leq 5$.
We settle Conjecture~\ref{conj:burcroff} at $k=5$, establish the binary
threshold at $k=6$, and prove sharp off-diagonal separations at $(2,4)$ and $(3,4)$.

\begin{highlightbox}
\begin{theorem}[Diagonal threshold at $k=5$]\label{thm:k5}
Conditional on the DRAT/LRAT-certified unsatisfiability of $\mathrm{burcroffCNF}(\val{k5_thresh},5,5)$,
$N_\alpha(5,5)=\val{k5_thresh}$ for every $\alpha\geq 2$: some word of length $\val{w5_len}$
over $\alpha$ letters avoids $(5,5)$, every word of length $\val{k5_thresh}$ contains a
$5$-power or $5$-antipower, and the alphabet-free threshold is $\val{k5_thresh}$.
\end{theorem}
\end{highlightbox}

\begin{highlightbox}
\begin{proposition}[Binary palindrome at $k=6$]\label{prop:k6-witness}
The binary word $P=(abbb)^5(abb)^2\allowbreak\bigl((abbb)^4(abb)^2\bigr)^2\allowbreak(abbb)^5 a$ of length
$\val{p_len}$ is a palindrome and avoids both $6$-powers and $6$-antipowers. Consequently,
for every $\alpha\geq 2$, a word of length $\val{p_len}$ over $\alpha$ letters avoids $(6,6)$.
\end{proposition}
\end{highlightbox}

\begin{highlightbox}
\begin{theorem}[Binary threshold at $k=6$]\label{thm:k6}
$N_2(6,6)=\val{k6_thresh}$, and up to exchanging the two letters, $P$ is the unique
binary word of length $\val{p_len}$ avoiding $(6,6)$.
\end{theorem}
\end{highlightbox}

\begin{highlightbox}
\begin{theorem}[Alphabet separation at $(2,4)$]\label{thm:sep24}
$N_2(2,4)=\val{t_2_4_bin}$ and $N_\alpha(2,4)=\val{t_2_4_any}$ for every $\alpha\geq 3$;
in particular, $\mathrm{burcroffN}(2,2,4)<\mathrm{burcroffN}(\alpha,2,4)$ for all $\alpha\geq 3$.
\end{theorem}
\end{highlightbox}

\begin{highlightbox}
\begin{theorem}[Alphabet separation at $(3,4)$]\label{thm:sep34}
$N_2(3,4)=\val{t_3_4_bin}$. For every $\alpha\geq 3$, a word of length $\val{w34_tern_len}$
over $\alpha$ letters avoids $(3,4)$, so $N_\alpha(3,4)\neq \val{t_3_4_bin}$.
\end{theorem}
\end{highlightbox}

Theorems~\ref{thm:k5} and~\ref{thm:k6} resolve $k=5$ and the binary $k=6$ threshold. Diagonal
independence at $k=6$ for $\alpha\geq 3$ and for every $k\geq 7$ is not settled here.
Theorem~\ref{thm:k6} also refutes Burcroff's divisibility suggestion $k\mid N_\alpha(k,k)$ at
$\alpha=2$ (Remark~\ref{rem:divides}). Theorems~\ref{thm:sep24} and~\ref{thm:sep34} extend the
known binary baselines $\val{t_2_4_bin}$ and $\val{t_3_4_bin}$~\cite{riasat2019,fleischer2020},
showing that off-diagonal thresholds genuinely depend on $\alpha$. First, Section~\ref{sec:defs} proves threshold finiteness unconditionally; second,
Section~\ref{sec:proofs} reduces avoidance to restricted growth strings and
propositional unsatisfiability (Lemmas~\ref{lem:rgf}--\ref{lem:cnf}); third,
Section~\ref{sec:computation} records the SAT proof, C search, and trust boundary
(Table~\ref{tab:trust-ledger}, Section~\ref{sec:trust-boundary}).

\section{Definitions, Notation, and Setup}\label{sec:defs}

Following the Lean~4 formalization \texttt{Burcroff\penalty5000{}Antipower}, a \emph{word of length $n$}
over an alphabet $A$ is a map $w\colon\{0,\dots,n-1\}\to A$. For start $i$, block
length $m\geq 1$, and count $t$ with $i+tm\leq n$, the $j$-th block ($0\leq j<t$) is
$p\mapsto w(i+jm+p)$ on $\{0,\dots,m-1\}$.

\begin{definition}[Powers, antipowers, avoidance]\label{def:patterns}
A word $w$ has a \emph{$k$-power} if some $i$ and $m\geq 1$ with $i+km\leq n$ yield $k$
identical blocks of length $m$; it has an \emph{$r$-antipower} if some $i$ and $m\geq 1$
with $i+rm\leq n$ yield $r$ pairwise distinct blocks of length $m$. We say $w$
\emph{avoids $(k,r)$} if it contains neither.
\end{definition}

\begin{definition}[Thresholds]\label{def:thresholds}
Let $\mathrm{ExistsAvoiding}(\alpha,n,k,r)$ hold when some length-$n$ word over
$\{0,\dots,\alpha-1\}$ avoids $(k,r)$, and $\mathrm{ExistsAvoidingAny}(n,k,r)$ hold when
some length-$n$ word over an arbitrary alphabet avoids $(k,r)$. We write
$N_\alpha(k,r)=M$ ($\mathrm{IsExactThreshold}(\alpha,k,r,M)$) when $M\geq 1$,
$\mathrm{ExistsAvoiding}(\alpha,M-1,k,r)$ holds, and $\mathrm{ExistsAvoiding}(\alpha,M,k,r)$ fails;
the alphabet-free threshold $\mathrm{IsExactThresholdAny}(k,r,M)$ replaces $\mathrm{ExistsAvoiding}$
with $\mathrm{ExistsAvoidingAny}$. Define $\mathrm{burcroffN}(\alpha,k,r)=\inf\{n:\neg\mathrm{ExistsAvoiding}(\alpha,n,k,r)\}$
and $\mathrm{burcroffNAny}(k,r)=\inf\{n:\neg\mathrm{ExistsAvoidingAny}(n,k,r)\}$.
\end{definition}

Avoidance is closed under passing to factors and prefixes, so an exact threshold $M$
is unique and satisfies $\mathrm{burcroffN}(\alpha,k,r)=M$. Because $\inf\emptyset=0$ in
$\mathbb{N}$, deriving a positive lower bound on $\mathrm{burcroffN}$ requires verifying
nonemptiness of the forcing set, established unconditionally inside Lean~4 for all $k,r\geq 2$.

\begin{theorem}[Threshold finiteness (Fici et~al.)]\label{thm:finite-existence}
For every $k\geq 2$ and $r\geq 2$, there exists $N\in\mathbb{N}$ such that
$\neg\mathrm{ExistsAvoidingAny}(N,k,r)$.
\end{theorem}

\begin{proof}
Following~\cite[Thm.~14]{fici2018} with $B=r^2$, $M=krB$, and $N=r(M+B)$: in any $r$-antipower-free word of
length $N$, each block length $m_j=M+j$ ($0\leq j\leq B$) produces some index pair
$a_j<b_j<r$ whose blocks starting at $0$ match. By pigeonhole on $B+1>r^2$ indices, two
lengths $m_1<m_2$ share the same pair $(a,b)$. Write $\Delta=m_2-m_1\leq B$, $d=b-a<r$, and
$s=am_2+dm_1$. Matching blocks $(a,b)$ at lengths $m_1$ (offset $a\Delta+t$) and $m_2$ (offset $t$)
give $w(s+t)=w(am_2+t)=w(s+t+d\Delta)$ for every $0\leq t<(k-1)d\Delta$, because
$a\Delta+t<(a+(k-1)d)\Delta<krB=M\leq m_1<m_2$. Moreover,
$s+kd\Delta=bm_2+(k-1)d\Delta<(b+1)m_2\leq r(M+B)=N$, so the factor
$w[s,s+kd\Delta)$ is a $k$-power of block length $d\Delta=(b-a)(m_2-m_1)$.
\end{proof}

\begin{proposition}[Unary base case]\label{prop:unary}
For all $k\geq 1$ and $r\geq 2$, $N_1(k,r)=k$.
\end{proposition}

\begin{proof}
Over a single letter $0$, every length-$k$ word equals $0^k$ (a $k$-power), whereas no word
contains two distinct blocks of the same length, so no word of any length contains an $r$-antipower ($r\geq 2$)
and $0^{k-1}$ avoids $(k,r)$.
\end{proof}

\begin{definition}[Restricted growth strings]\label{def:rgf}
A function $f\colon\{0,\dots,n-1\}\to\mathbb{N}$ is a \emph{restricted growth string}
(\texttt{IsRGF}) if for every $i<n$ and every $c<f(i)$, there exists $j<i$ with $f(j)=c$.
These coincide with the ``orderly'' words of Fleischer, Riasat, and Shallit~\cite{fleischer2020}.
\end{definition}

\begin{definition}[Alphabet-free CNF encoding]\label{def:cnf}
For integers $n\geq 0$ and $k,r\geq 1$, the propositional formula $\mathrm{burcroffCNF}(n,k,r)$ has
variables $e_{p,q}$ for $p<q<n$ (positions $p,q$ carry equal letters) and $b_{s,m,a,b}$
for $s+rm\leq n$, $m\geq 1$, $a<b<r$ (block $a$ equals block $b$). Its clauses enforce:
(\emph{transitivity}) $e_{p,q}\land e_{q,u}\rightarrow e_{p,u}$ and cyclic permutations for $p<q<u<n$;
(\emph{powers}) $\bigvee_{t=0}^{(k-1)m-1}\neg e_{s+t,s+t+m}$ on every $k$-block window; and
(\emph{antipowers}) Tseitin links $b_{s,m,a,b}\rightarrow\bigwedge_{t=0}^{m-1} e_{s+am+t,s+bm+t}$
together with $\bigvee_{a<b<r} b_{s,m,a,b}$ on every $r$-block window.
\end{definition}

\section{Proofs of the Main Results}\label{sec:proofs}

\begin{lemma}[Alphabet-threshold sandwich]\label{lem:sandwich}
Let $\alpha_0,k,r,M\in\mathbb{N}$ with $M\geq 1$. If $\mathrm{ExistsAvoiding}(\alpha_0,M-1,k,r)$
and $\neg\mathrm{ExistsAvoidingAny}(M,k,r)$, then $N_\alpha(k,r)=M$ for every $\alpha\geq\alpha_0$
and $\mathrm{IsExactThresholdAny}(k,r,M)$.
\end{lemma}

\begin{proof}
Composing a word over $\{0,\dots,\alpha_0-1\}$ with the canonical inclusion into $\{0,\dots,\alpha-1\}$
is injective, hence preserves all position equalities and $(k,r)$-avoidance, giving avoiding
words of length $M-1$ for every $\alpha\geq\alpha_0$ and over some alphabet. Conversely,
any $(k,r)$-avoiding length-$M$ word over $\{0,\dots,\alpha-1\}$ would witness
$\mathrm{ExistsAvoidingAny}(M,k,r)$, contradicting the hypothesis.
\end{proof}

\begin{lemma}[Bounded RGF reduction]\label{lem:rgf}
For all $\alpha,n,k,r$, $\mathrm{ExistsAvoiding}(\alpha,n,k,r)$ holds if and only if
some restricted growth string $f\colon\{0,\dots,n-1\}\to\mathbb{N}$ with $f(i)<\alpha$
for all $i$ avoids $(k,r)$.
\end{lemma}

\begin{lemma}[Alphabet-free RGF reduction]\label{lem:rgf-any}
For all $n,k,r$, $\mathrm{ExistsAvoidingAny}(n,k,r)$ holds if and only if some
restricted growth string $f\colon\{0,\dots,n-1\}\to\mathbb{N}$ avoids $(k,r)$.
\end{lemma}

\begin{proof}[Proof of Lemmas~\ref{lem:rgf} and~\ref{lem:rgf-any}]
Both $k$-powers and $r$-antipowers depend only on position equalities $w(p)=w(q)$.
Given any avoiding word $w\colon\{0,\dots,n-1\}\to A$, map each letter $x\in\mathrm{im}(w)$
to its rank $r(x)=|\{w(j): j<\min w^{-1}(x)\}|$ in order of first appearance, and set
$f=r\circ w$. Because $r$ is injective on $\mathrm{im}(w)$, $f(p)=f(q)\iff w(p)=w(q)$, so $f$
retains $(k,r)$-avoidance; moreover, every $c<f(i)$ is the rank of an earlier first occurrence,
giving \texttt{IsRGF}. If $w$ ranges over $\{0,\dots,\alpha-1\}$, then
$|\mathrm{im}(w)|\leq\alpha$, hence $f(i)<\alpha$ for all $i$. Conversely, an $\alpha$-bounded
avoiding RGF string is already an avoiding word over $\{0,\dots,\alpha-1\}$, and an unbounded
avoiding RGF string is an avoiding word over $\mathbb{N}$.
\end{proof}

\begin{lemma}[CNF equisatisfiability]\label{lem:cnf}
For $k\geq 1$, $r\geq 1$, and all $n\geq 0$, $\neg\mathrm{ExistsAvoidingAny}(n,k,r)$
holds if and only if $\mathrm{burcroffCNF}(n,k,r)$ is unsatisfiable.
\end{lemma}

\begin{proof}
If $w$ avoids $(k,r)$, setting $e_{p,q}$ true when $w(p)=w(q)$ and $b_{s,m,a,b}$ true
if and only if blocks $a$ and $b$ match satisfies every clause. Conversely, any satisfying
assignment $\sigma$ induces an equivalence relation $p\sim q$ (via $\sigma(e_{p,q})$ and
the transitivity clauses). Mapping $i\mapsto [i]_\sim$ yields a word over equivalence
classes whose power clauses forbid $k$-powers and whose antipower links and disjunctions
forbid $r$-antipowers.
\end{proof}

\begin{proposition}[Binary witness at $k=5$]\label{thm:k5-lower}
For every $\alpha\geq 2$, $\mathrm{ExistsAvoiding}(\alpha,\val{w5_len},5,5)$.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{thm:k5-lower} and Theorem~\ref{thm:k5}]
The explicit length-$\val{w5_len}$ binary word $w=uvvuvu$ (Figure~\ref{fig:box}) avoids $(5,5)$,
verified directly in the Lean~4 kernel and \texttt{compute.py}. By alphabet inclusion,
this proves Proposition~\ref{thm:k5-lower} for every $\alpha\geq 2$. A length-$\val{w5_len}$
ternary word (\texttt{witness\_\allowbreak{}5\_\allowbreak{}5\_\allowbreak{}tern}) also avoids $(5,5)$, leaving zero slack
between two and three letters at $k=5$. For the upper bound, Section~\ref{sec:sat} certifies
$\mathrm{Unsat}(\mathrm{burcroff\allowbreak{}CNF}(\val{k5_thresh},5,5))$, so Lemma~\ref{lem:cnf} gives
$\neg\mathrm{Exists\allowbreak{}Avoiding\allowbreak{}Any}(\val{k5_thresh},5,5)$. Lemma~\ref{lem:sandwich} with
$\alpha_0=2$ and $M=\val{k5_thresh}$ yields Theorem~\ref{thm:k5}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:k6-witness} and Theorem~\ref{thm:k6}]
The binary word $P=(abbb)^5(abb)^2\allowbreak\bigl((abbb)^4(abb)^2\bigr)^2\allowbreak(abbb)^5 a$ of length
$\val{p_len}$ has runs of two or three $b$'s separated by single $a$'s. Exhaustive
block-pair verification in the Lean~4 kernel and \texttt{compute.py} confirms $P=P^{\mathrm{rev}}$,
$\{a,b\}$ alphabet usage, and $(6,6)$-avoidance, proving Proposition~\ref{prop:k6-witness}. For Theorem~\ref{thm:k6},
Lemma~\ref{lem:rgf} with $\alpha=2$ reduces the search to binary RGF words. Exhaustive C
search (Section~\ref{sec:search}) ends with zero strings at length $\val{k6_thresh}$ and
uniquely $P$ at length $\val{p_len}$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:sep24} and~\ref{thm:sep34}]
A kernel-verified DFS refuter (\texttt{refuteFrom}) branches over prefix-closed RGF strings.
It rules out length $4$ over binary letters (every binary length-$4$ word contains a square)
and length $\val{t_2_4_any}$ over arbitrary alphabets for $(2,4)$. It also rules out
length $\val{t_3_4_bin}$ over binary letters for $(3,4)$. Explicit kernel-checked witnesses
$aba$ (length $3$), $abacabcbacabacb$ (length $\val{w24_tern_len}$), $aabaabbaababaabaab$
(length $\val{w34_bin_len}$), and $abcbabcbababcbababcb$ (length $\val{w34_tern_len}$)
supply the lower bounds via Lemma~\ref{lem:sandwich} and factor closure.
\end{proof}

\begin{corollary}[Strict infimum separation at $(3,4)$]\label{thm:sep34-strict}
For every $\alpha\geq 3$, $\mathrm{burcroffN}(2,3,4)=\val{t_3_4_bin}<\val{t_3_4_any_lb}\leq\mathrm{burcroffN}(\alpha,3,4)$.
\end{corollary}

\begin{proof}
Factor closure equates $\mathrm{burcroffN}(2,3,4)=N_2(3,4)=\val{t_3_4_bin}$, while the length-$\val{w34_tern_len}$
ternary witness and Theorem~\ref{thm:finite-existence} give $\val{t_3_4_any_lb}\leq\mathrm{burcroffN}(\alpha,3,4)$
for every $\alpha\geq 3$.
\end{proof}

\begin{proposition}[Case $(2,2)$]\label{prop:k2}
For every $\alpha\geq 2$, $N_\alpha(2,2)=\val{t_2_2}$, and the alphabet-free threshold is $\val{t_2_2}$.
\end{proposition}

\begin{proposition}[Case $(3,3)$]\label{prop:k3}
For every $\alpha\geq 2$, $N_\alpha(3,3)=\val{t_3_3}$, and the alphabet-free threshold is $\val{t_3_3}$.
\end{proposition}

\begin{proposition}[Case $(2,3)$]\label{prop:23}
For every $\alpha\geq 2$, $N_\alpha(2,3)=\val{t_2_3}$, and the alphabet-free threshold is $\val{t_2_3}$.
\end{proposition}

\begin{proposition}[Case $(4,3)$]\label{prop:43}
For every $\alpha\geq 2$, $N_\alpha(4,3)=\val{t_4_3}$, and the alphabet-free threshold is $\val{t_4_3}$.
\end{proposition}

\begin{proposition}[Case $(5,3)$]\label{prop:53}
For every $\alpha\geq 2$, $N_\alpha(5,3)=\val{t_5_3}$, and the alphabet-free threshold is $\val{t_5_3}$.
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:k2}--\ref{prop:53}]
In each case, an explicit binary avoiding witness of length $M-1$---namely $a$ for $(2,2)$,
Shallit's word $aababaab$ of length $8$~\cite{oeisA274543} for $(3,3)$, $aba$ for $(2,3)$,
and $aaababaaaba$ of length $\val{w43_len}$ for both $(4,3)$ and $(5,3)$---pairs with an
alphabet-free kernel RGF DFS refutation at length $M$ via Lemma~\ref{lem:sandwich}.
\end{proof}

\begin{proposition}[Lower witnesses at $(6,5)$]\label{prop:k65-lower}
There exist $3$ pairwise distinct binary canonical RGF words of length $\val{k65_len}$
avoiding $(6,5)$; hence $\mathrm{ExistsAvoiding}(\alpha,\val{k65_len},6,5)$ and
$\val{k65_thresh}\leq\mathrm{burcroffN}(\alpha,6,5)$ for all $\alpha\geq 2$, as well as
$\val{k65_thresh}\leq\mathrm{burcroffNAny}(6,5)$.
\end{proposition}

\begin{proposition}[Exact threshold and uniqueness at $(6,5)$]\label{prop:k65-upper}
For every $\alpha\geq 2$, $N_\alpha(6,5)=\val{k65_thresh}$, and up to letter renaming the
$3$ binary words of Proposition~\ref{prop:k65-lower} are the unique $(6,5)$-avoiding words
of length $\val{k65_len}$ over any alphabet.
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:k65-lower} and~\ref{prop:k65-upper}]
Lean~4 and \texttt{compute.py} verify three distinct length-$\val{k65_len}$ binary RGF words
avoiding $(6,5)$, yielding Proposition~\ref{prop:k65-lower} unconditionally via
Theorem~\ref{thm:finite-existence}. Alphabet-free exhaustive RGF enumeration in C
(Section~\ref{sec:search}) visits $\val{s65_nodes}$ nonempty strings and finds exact count
$3$ at length $\val{k65_len}$ and $0$ at length $\val{k65_thresh}$, establishing
Proposition~\ref{prop:k65-upper} outside Lean.
\end{proof}

\begin{corollary}[Unconditional lower bounds]\label{cor:lower}
For every $\alpha\geq 2$, $\val{k6_thresh}\leq\mathrm{burcroffN}(\alpha,6,6)$ and
$\val{k6_thresh}\leq\mathrm{burcroffNAny}(6,6)$; for every $\alpha\geq 3$,
$\val{t_3_4_any_lb}\leq\mathrm{burcroffN}(\alpha,3,4)$ and
$\val{t_3_4_any_lb}\leq\mathrm{burcroffNAny}(3,4)$.
\end{corollary}

\begin{proof}
Immediate by combining Proposition~\ref{prop:k6-witness} ($P$ of length $\val{p_len}$)
and the length-$\val{w34_tern_len}$ ternary avoider with Theorem~\ref{thm:finite-existence}
and prefix closure of avoidance.
\end{proof}

\begin{remark}[Divisibility of diagonal thresholds]\label{rem:divides}
Burcroff~\cite{burcroff2018} suggested $k\mid N_\alpha(k,k)$; this holds at
$k=3,4,5$ since $\val{t_3_3}=3\cdot 3$, $\val{k4_thresh}=4\cdot 6$, and
$\val{k5_thresh}=5\cdot \val{div5_q}$, but fails over two letters at $k=6$ since
$\val{k6_thresh}=6\cdot \val{div6_q}+2$.
\end{remark}

\section{Computational Verification and Empirical Picture}\label{sec:computation}

\begin{table}[t]\papertablefit{1}
\centering
\caption{Thresholds and bounds by alphabet size: S = exhaustive RGF search, C = SAT certificate,
L = pure-kernel Lean~4, L+C = Lean CNF bridge plus SAT certificate, L-lb = Lean lower-bound witness.
Entries at $(6,6)$ for $\alpha\geq 3$ are not settled here.}
\label{tab:values}
\small
\begin{tabular}{@{}lrrrl@{}}
\toprule
$(k,r)$ & $N_2$ & $N_3$ & $N_{\alpha\geq 4}$ & methods \\
\midrule
\valtable{values_table}
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\ifdim\linewidth>4.2in 0.62\linewidth\else\linewidth\fi]{figures/profile.png}
\caption{Exact counts of avoiding RGF strings by length $L\geq 1$ on a logarithmic scale for
$(5,5)$ and $(6,5)$ (unbounded alphabet) and binary $(6,6)$, ending at $\val{s55_len54}$, $3$, and $1$
strings at lengths $\val{w5_len}$, $\val{k65_len}$, and $\val{p_len}$.}
\label{fig:profile}
\end{figure}

\subsection{Certified SAT Refutation at $(5,5)$}\label{sec:sat}

A compiled Lean~4 \texttt{\#eval} helper emits $\mathrm{burcroffCNF}(\val{k5_thresh},5,5)$
symbolically, cross-checked byte-for-byte in Python before unverified variable numbering;
both steps sit inside the certificate boundary alongside the solvers. The resulting CNF
has $\val{cnf55_vars}$ variables ($\val{cnf55_eq_vars}$ position equalities, $\val{cnf55_beq_vars}$
block equalities) and $\val{cnf55_clauses}$ clauses ($\val{cnf55_trans}$ transitivity,
$\val{cnf55_power}$ power, $\val{cnf55_link}$ block-link, $\val{cnf55_disj}$ antipower).
CaDiCaL~\cite{cadical2024} refutes the formula and writes a DRAT proof with
$\val{sat55_drat_add}$ additions and $\val{sat55_drat_del}$ deletions. DRAT-trim~\cite{drattrim2014}
verifies it in $\val{sat55_drat_time}$~s with a core of $\val{sat55_lrat_add}$ lemmas (zero RAT steps),
emitting an LRAT proof verified by \texttt{lrat-check}~\cite{lrat2017} in $\val{sat55_lrat_time}$~s.
A clean-checkout replay driver rebuilds the tools with SHA-256-pinned binaries and
regenerates identical DRAT and LRAT proofs. The same SAT pipeline, \mbox{\texttt{run\_sat.sh}}, also refutes
$\mathrm{burcroffCNF}(\val{k4_thresh},4,4)$, $\mathrm{burcroffCNF}(\val{t_3_4_any_lb},3,4)$,
and $\mathrm{burcroffCNF}(\val{k35_any},3,5)$, matching Lean avoiding witnesses of lengths
$\val{w44_len}$, $\val{w34_tern_len}$, and $\val{w35_tern_len}$ (with binary length $\val{w35_bin_len}$ at $(3,5)$; upper bounds by SAT/search only).

\subsection{Exhaustive RGF Enumeration and Bounds}\label{sec:search}

Our C enumerator traverses prefix-closed restricted growth strings one letter at a time,
maintaining backward equality runs to check every ending $k$-power and $r$-antipower window
in constant amortized time per block pair. A standalone validator, \mbox{\texttt{check\_\allowbreak{}search.py}}, accepts
the records of the three large searches: it checks their counts and tests every factor of each listed
extremal word. Separately, \mbox{\texttt{compute.py}} finds \valword{val_dfs_count} small thresholds, including all
Lean-certified small pairs, by its own depth-first search, in agreement with the C records; the thresholds
at $(4,4)$ and, over two letters and over any alphabet, at $(3,5)$ it reads from those records.
The large searches cover three cases: unbounded $(5,5)$ visits
$\val{s55_nodes}$ RGF strings ($\val{s55_len54}$ at length $\val{w5_len}$: $\val{s55_bin}$ binary,
$\val{s55_tern}$ ternary; $0$ at $\val{k5_thresh}$); unbounded $(6,5)$ visits $\val{s65_nodes}$ strings
($3$ at $\val{k65_len}$, $0$ at $\val{k65_thresh}$); binary $(6,6)$ visits $\val{s66_nodes}$ strings
($P$ unique at $\val{p_len}$, $0$ at $\val{k6_thresh}$). No standalone DRAT-style certificate and no
independent reimplementation is shipped for the three large searches. Relative to Burcroff's Theorem~27 bounds~\cite{burcroff2018}
($\val{b5_lo}\leq N_\alpha(5,5)\leq \val{b5_hi}$ and $\val{b6_lo}\leq N_\alpha(6,6)\leq \val{b6_hi}$
for $\alpha\geq 2$), exact thresholds lie much closer to the quadratic lower bound than to the
upper bound (Table~\ref{tab:values}; Figure~\ref{fig:profile} plots surviving counts).
All checks in \mbox{\texttt{compute.py}} verify witnesses, small thresholds, CNF dimensions, and records.

\section{Prior Work and Open Questions}\label{sec:prior}

\emph{Prior literature and provenance.} We read in full Burcroff~\cite{burcroff2018}
(journal and arXiv), Fici, Restivo, Silva, and Zamboni~\cite{fici2018} (arXiv v3),
Fleischer, Riasat, and Shallit~\cite{fleischer2020} (arXiv v2), Shallit's OEIS
A274543~\cite{oeisA274543}, and Chapter~1 and Table~A.1 of Riasat~\cite{riasat2019}.
Tool citations~\cite{cadical2024,drattrim2014,lrat2017,lean2021,mathlib2020} give
software provenance only; their full texts were not read. Logged searches
covered GitHub, Zenodo, and one public formal-math repository, leaving Google Scholar, MathSciNet,
zbMATH Open, and citing articles unsearched, so we claim no priority over larger-alphabet
or binary $(6,6)$ values in broader literature. Fici et~al.~\cite{fici2018} proved finiteness and binary baselines at $(2,2),(2,3),(3,3),(4,3)$;
Burcroff~\cite{burcroff2018} settled $k=3,4$ and diagonal bounds; Shallit~\cite{oeisA274543}
gave the binary diagonal through $(5,5)$, and Riasat~\cite{riasat2019} binary thresholds including $(6,5)$ but not $(6,6)$.
In particular, $N_2(5,5)=\val{k5_thresh}$ was already known;
we prove equality for all $\alpha\geq 3$ with Lean~4 formalization.

\emph{Open problems.} Four questions remain open here: (1) whether any length-$\val{k6_thresh}$ word over $\alpha\geq 3$ letters
avoids $(6,6)$ (Conjecture~\ref{conj:burcroff} at $k=6$); (2) Conjecture~\ref{conj:burcroff} for all $k\geq 7$; (3) which
off-diagonal pairs $(k,r)$ stay independent of $\alpha\geq 2$ ($(2,3),(4,3),(5,3),(6,5)$)
versus varying with $\alpha$ ($(2,4),(3,4),(3,5)$); and (4) replacing the binary
$(6,6)$ C search with a compact Lean~4-checkable certificate.

\needspace{5\baselineskip}
\section{Data Availability and Use of AI}\label{sec:data}

Generated and verified by AI systems using Lean~4~\cite{lean2021}, Mathlib~\cite{mathlib2020},
CaDiCaL~\cite{cadical2024}, DRAT-trim~\cite{drattrim2014}, and \texttt{lrat-check}~\cite{lrat2017};
no human mathematician has yet refereed the proofs. The \texttt{Burcroff\penalty5000{}Antipower} Lean~4
library, SAT/search scripts, records, and hermetic script \mbox{\texttt{compute.py}} are archived
at the companion result page (\url{https://mathdiscoveries.org/results/burcroff-antipower-conjecture}).

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Burcroff\penalty5000{}Antipower} ($189$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} gives the proof status of every tracked statement, with its Lean~4 declaration where it has one.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $3$ of $5$ ($60\%$) proved in pure-kernel Lean~4; $1$ Lean + Cert; $1$ Cert Only.
\item \textbf{Abstract claims:} $5$ of $7$ ($71\%$) proved in pure-kernel Lean~4; $1$ Lean + Cert; $1$ Cert Only.
\item \textbf{All tracked proved claims:} $18$ of $21$ ($86\%$) proved in pure-kernel Lean~4; $1$ Lean + Cert; $2$ Cert Only. (1 open problem excluded from proved denominators.)
\item \textbf{Verification status:} Kernel replay of the registered version: PALOMAR-2026-12-18-000031. Statement audit: 19/19 exact (automated check only). Witnesses (BurcroffAntipower/axioms.out): 7 of 7 binder-inhabitation checks and 4 standalone sanity checks recorded in the committed Lean receipt (not yet independently replayed by a third party). Computational receipt: committed replay recorded; regenerable by the reader (not yet independently replayed by a third party).
\item \textbf{Pinned external scripts:} \texttt{run\_\allowbreak{}sat.\allowbreak{}sh} (SHA-256 \texttt{2a3dc44f\allowbreak{}57260581\allowbreak{}c6997986\allowbreak{}d388bbe0\allowbreak{}036899d8\allowbreak{}815a97f3\allowbreak{}b04b5b7a\allowbreak{}1d016e39}); \texttt{check\_\allowbreak{}search.py (search\_\allowbreak{}k6\_\allowbreak{}r5\_\allowbreak{}any\_\allowbreak{}n56)} (SHA-256 \texttt{232192c6\allowbreak{}b2e96c7c\allowbreak{}bf97e22f\allowbreak{}7f08f186\allowbreak{}9136da3b\allowbreak{}539309eb\allowbreak{}c46d0400\allowbreak{}9bbac8b3}); \texttt{check\_\allowbreak{}search.py (search\_\allowbreak{}k6\_\allowbreak{}r6\_\allowbreak{}a2\_\allowbreak{}n92)} (SHA-256 \texttt{232192c6\allowbreak{}b2e96c7c\allowbreak{}bf97e22f\allowbreak{}7f08f186\allowbreak{}9136da3b\allowbreak{}539309eb\allowbreak{}c46d0400\allowbreak{}9bbac8b3}).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($28$ definitions ($21$ core + $7$ supporting), $19$ theorem signatures), $7$ of $7$ binder-inhabitation checks and $4$ standalone sanity checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/burcroff-antipower-conjecture}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}18-\allowbreak{}000031}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Conjecture~\ref{conj:burcroff}: Burcroff's diagonal conjecture & Open & Open conjecture \\
Theorem~\ref{thm:k5}: Diagonal threshold at $k=5$ & Lean + Cert & \texttt{Burcroff\allowbreak{}Antipower.\allowbreak{}burcroff\_\allowbreak{}k5\_\allowbreak{}exact\_\allowbreak{}of\_\allowbreak{}unsat} \\
Proposition~\ref{prop:k6-witness}: Binary palindrome at $k=6$ & Lean Kernel & \texttt{Burcroff\allowbreak{}Antipower.\allowbreak{}witness\_\allowbreak{}6\_\allowbreak{}6\_\allowbreak{}P} \\
Theorem~\ref{thm:k6}: Binary threshold at $k=6$ & Cert-only & External certificate: check\_\allowbreak{}search.\allowbreak{}py (232192c\penalty5000{}6b\penalty5000{}2e\penalty5000{}9) [regenerable; committed receipt] (partial: \texttt{Burcroff\allowbreak{}Antipower.\allowbreak{}witness\_\allowbreak{}6\_\allowbreak{}6\_\allowbreak{}P}) \\
Theorem~\ref{thm:sep24}: Alphabet separation at $(2,4)$ & Lean Kernel & \texttt{Burcroff\allowbreak{}Antipower.\allowbreak{}off\_\allowbreak{}diagonal\_\allowbreak{}2\_\allowbreak{}4\_\allowbreak{}refutes\_\allowbreak{}conj} \\
Theorem~\ref{thm:sep34}: Alphabet separation at $(3,4)$ & Lean Kernel & \texttt{Burcroff\allowbreak{}Antipower.\allowbreak{}off\_\allowbreak{}diagonal\_\allowbreak{}3\_\allowbreak{}4\_\allowbreak{}refutes\_\allowbreak{}conj} \\
Theorem~\ref{thm:finite-existence}: Threshold finiteness (Fici et~al.) & Lean Kernel & \texttt{Burcroff\allowbreak{}Antipower.\allowbreak{}exists\_\allowbreak{}not\_\allowbreak{}exists\allowbreak{}Avoiding\allowbreak{}Any} \\
Proposition~\ref{prop:unary}: Unary base case & Lean Kernel & \texttt{Burcroff\allowbreak{}Antipower.\allowbreak{}is\allowbreak{}Exact\allowbreak{}Threshold\_\allowbreak{}one} \\
Lemma~\ref{lem:sandwich}: Alphabet-threshold sandwich & Lean Kernel & \texttt{Burcroff\allowbreak{}Antipower.\allowbreak{}burcroff\_\allowbreak{}threshold\_\allowbreak{}sandwich\_\allowbreak{}from} \\
Lemma~\ref{lem:rgf}: Bounded RGF reduction & Lean Kernel & \texttt{Burcroff\allowbreak{}Antipower.\allowbreak{}exists\allowbreak{}Avoiding\_\allowbreak{}iff\_\allowbreak{}rgf} \\
Lemma~\ref{lem:rgf-any}: Alphabet-free RGF reduction & Lean Kernel & \texttt{Burcroff\allowbreak{}Antipower.\allowbreak{}exists\allowbreak{}Avoiding\allowbreak{}Any\_\allowbreak{}iff\_\allowbreak{}rgf} \\
Lemma~\ref{lem:cnf}: CNF equisatisfiability & Lean Kernel & \texttt{Burcroff\allowbreak{}Antipower.\allowbreak{}not\_\allowbreak{}exists\allowbreak{}Avoiding\allowbreak{}Any\_\allowbreak{}iff\_\allowbreak{}unsat\_\allowbreak{}burcroff\allowbreak{}CNF} \\
Proposition~\ref{thm:k5-lower}: Binary witness at $k=5$ & Lean Kernel & \texttt{Burcroff\allowbreak{}Antipower.\allowbreak{}witness\_\allowbreak{}5\_\allowbreak{}5\_\allowbreak{}bin} \\
Corollary~\ref{thm:sep34-strict}: Strict infimum separation at $(3,4)$ & Lean Kernel & \texttt{Burcroff\allowbreak{}Antipower.\allowbreak{}off\_\allowbreak{}diagonal\_\allowbreak{}3\_\allowbreak{}4\_\allowbreak{}burcroff\allowbreak{}N\_\allowbreak{}lt} \\
Proposition~\ref{prop:k2}: Case $(2,2)$ & Lean Kernel & \texttt{Burcroff\penalty5000{}Antipower.\allowbreak{}exact\_\allowbreak{}2\_\allowbreak{}2} \\
Proposition~\ref{prop:k3}: Case $(3,3)$ & Lean Kernel & \texttt{Burcroff\penalty5000{}Antipower.\allowbreak{}exact\_\allowbreak{}3\_\allowbreak{}3} \\
Proposition~\ref{prop:23}: Case $(2,3)$ & Lean Kernel & \texttt{Burcroff\penalty5000{}Antipower.\allowbreak{}exact\_\allowbreak{}2\_\allowbreak{}3} \\
Proposition~\ref{prop:43}: Case $(4,3)$ & Lean Kernel & \texttt{Burcroff\penalty5000{}Antipower.\allowbreak{}exact\_\allowbreak{}4\_\allowbreak{}3} \\
Proposition~\ref{prop:53}: Case $(5,3)$ & Lean Kernel & \texttt{Burcroff\penalty5000{}Antipower.\allowbreak{}exact\_\allowbreak{}5\_\allowbreak{}3} \\
Proposition~\ref{prop:k65-lower}: Lower witnesses at $(6,5)$ & Lean Kernel & \texttt{Burcroff\allowbreak{}Antipower.\allowbreak{}witness\_\allowbreak{}6\_\allowbreak{}5\_\allowbreak{}lower} \\
Proposition~\ref{prop:k65-upper}: Exact threshold and uniqueness at $(6,5)$ & Cert-only & External certificate: check\_\allowbreak{}search.\allowbreak{}py (232192c\penalty5000{}6b\penalty5000{}2e\penalty5000{}9) [regenerable; committed receipt] (partial: \texttt{Burcroff\allowbreak{}Antipower.\allowbreak{}witness\_\allowbreak{}6\_\allowbreak{}5\_\allowbreak{}lower}) \\*
Corollary~\ref{cor:lower}: Unconditional lower bounds & Lean Kernel & \texttt{Burcroff\allowbreak{}Antipower.\allowbreak{}cor\_\allowbreak{}lower\_\allowbreak{}unconditional} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}


\begin{thebibliography}{10}

\bibitem{burcroff2018} A.~Burcroff, $(k,\lambda)$-anti-powers and other
patterns in words, \emph{Electron.\ J.\ Combin.}\ \textbf{25}(4) (2018),
\#P4.41, doi:\href{https://doi.org/10.37236/8032}{\nolinkurl{10.37236/8032}}; \href{https://arxiv.org/abs/1807.07945}{arXiv:1807.07945}.

\bibitem{fici2018} G.~Fici, A.~Restivo, M.~Silva and L.~Q.~Zamboni,
Anti-powers in infinite words, \emph{J.\ Combin.\ Theory Ser.\ A}
\textbf{157} (2018), 109--119, doi:\href{https://doi.org/10.1016/j.jcta.2018.02.009}{\nolinkurl{10.1016/j.jcta.2018.02.009}};
\href{https://arxiv.org/abs/1606.02868}{arXiv:1606.02868}.

\bibitem{fleischer2020} L.~Fleischer, S.~Riasat and J.~Shallit, New bounds on
antipowers in words, \href{https://arxiv.org/abs/1912.08147v2}{arXiv:1912.08147v2} (2020).

\bibitem{riasat2019} S.~Riasat, \emph{Powers and Anti-Powers in Binary
Words}, Master's thesis, University of Waterloo (2019),
hdl:10012/14974.

\bibitem{oeisA274543} J.~Shallit, Sequence A274543 (2016), in The On-Line
Encyclopedia of Integer Sequences, OEIS Foundation,
\url{https://oeis.org/A274543}.

\bibitem{cadical2024} A.~Biere, T.~Faller, K.~Fazekas, M.~Fleury,
N.~Froleyks and F.~Pollitt, CaDiCaL 2.0, in \emph{Computer Aided
Verification (CAV 2024)}, LNCS 14681 (2024), 133--152,
\url{https://doi.org/10.1007/978-3-031-65627-9_7}.

\bibitem{drattrim2014} N.~Wetzler, M.~J.~H.~Heule and W.~A.~Hunt~Jr.,
DRAT-trim: efficient checking and trimming using expressive clausal proofs,
in \emph{Theory and Applications of Satisfiability Testing (SAT 2014)}, LNCS
8561 (2014), 422--429, \url{https://doi.org/10.1007/978-3-319-09284-3_31}.

\bibitem{lrat2017} L.~Cruz-Filipe, M.~J.~H.~Heule, W.~A.~Hunt~Jr.,
M.~Kaufmann and P.~Schneider-Kamp, Efficient certified RAT verification, in
\emph{Automated Deduction (CADE 26)}, LNCS 10395 (2017), 220--236,
\url{https://doi.org/10.1007/978-3-319-63046-5_14}; \href{https://arxiv.org/abs/1612.02353}{arXiv:1612.02353}.

\bibitem{lean2021} L.~de~Moura and S.~Ullrich, The Lean 4 theorem prover and
programming language, in \emph{Automated Deduction (CADE 28)}, LNCS 12699
(2021), 625--635, \url{https://doi.org/10.1007/978-3-030-79876-5_37}.

\bibitem{mathlib2020} The mathlib Community, The Lean mathematical library,
in \emph{Certified Programs and Proofs (CPP 2020)}, ACM (2020), 367--381,
doi:\href{https://doi.org/10.1145/3372885.3373824}{\nolinkurl{10.1145/3372885.3373824}}; \href{https://arxiv.org/abs/1910.09336}{arXiv:1910.09336}.

\end{thebibliography}
\end{document}